\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Public-key encryption from the densest-sublattice problem within O~(sqrt n), classically},pdfauthor={Yan Ru Pei},pdfkeywords={lattice-based cryptography, learning with errors, densest sublattice, GapSVP, Regev encryption, Arakelov geometry, tensor semistability, Bost conjecture}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\nd}{\operatorname{nd}}
\newcommand{\ndmin}{\operatorname{nd}_{\min}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\mumax}{\widehat{\mu}_{\max}}
\newcommand{\LWE}{\mathrm{LWE}}

\title{Public-key encryption from the densest-sublattice problem within $\tilde O(\sqrt n)$, classically}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24704694}{DOI 10.5281/zenodo.24704694}}}

\begin{document}
\maketitle

\begin{abstract}
A recent paper in Anthropic's formal-mathematics release proves, by a classical reduction, that Regev's public-key encryption scheme in dimension $kn$ with modulus $2^n$ is IND-CPA secure unless GapSVP in rank $n$ within $Cn(\ln n)^{3/2+1/c_0}$ is solvable in probabilistic polynomial time. Its Remark~7.17 observes that the promise $\lambda_1(L)\le d$ in the underlying reduction could be weakened to $\ndmin(L)\le d$, where $\ndmin(L)$ is the least normalized determinant $\det(U)^{1/\rk U}$ of a nonzero sublattice $U$ of $L$, provided that $\ndmin$ is multiplicative on tensor products of lattices, a question of Bost. Chen and Yuan have recently proved Bost's tensor semistability conjecture in all ranks. Specialized to the rational numbers, their theorem is exactly this multiplicativity, so the weakened promise holds unconditionally. Consequently, decision LWE in dimension $kn$ with noise rate $\alpha$ and $\alpha q\ge2^{n/2}$ is classically at least as hard as the gap densest-sublattice problem in rank $n$ within $C\sqrt{kn}\,T_0(T_0/\alpha)^{1/k}$, $T_0=\ln n+\sqrt{k\ln\ln n}$, by a reduction running in time $(n(\ln n)^k)^C$; and Regev's scheme with the parameters above is IND-CPA secure unless the gap densest-sublattice problem in rank $n$ within $C\sqrt n(\ln n)^{3/2+1/c_0}$ is solvable in classical probabilistic polynomial time. The same paper obtains the densest-sublattice reduction only in time $n^{Ck}$, which is superpolynomial in the regime $k=\Theta(\log n/\log\log n)$ that gives these factors. Since GapSVP within $\sqrt n\,\gamma$ reduces to the gap densest-sublattice problem within $\gamma$ by the identity map, the new hardness assumption is implied by the old one. The note combines two published results; the proofs are theirs.
\end{abstract}

\section{Results}\label{sec:results}

Lattices are discrete subgroups of a Euclidean space. For a lattice $U\neq0$ of rank $r$ put $\nd(U)=\covol(U)^{1/r}$, the $r$-th root of the volume of $\operatorname{span}U/U$, and for a lattice $L\ne0$ let $\ndmin(L)$ be the minimum of $\nd(U)$ over the sublattices $U\ne0$ of $L$, of all ranks \cite[Definition~1.1(a)]{ant26p4}; it is $\tau(L)$ in \cite[Definition~2.2]{dadush19}. For a lattice $L$ of rank $n$, Minkowski's first theorem gives $\lambda_1(L)/\sqrt n\le\ndmin(L)\le\lambda_1(L)$. For lattices $U\subset\R^r$ and $U'\subset\R^{r'}$, $U\otimes U'$ is the lattice generated by the matrices $xy^{\mathsf T}$, $x\in U$, $y\in U'$, in $\R^{r\times r'}$ with the Frobenius norm \cite[p.~9]{ant26p4}.

We use the definitions of \cite[Definition~1.1]{ant26p4}: $\LWE_{n',m,q,\alpha}$ is the problem of distinguishing $m$ samples $(a,\langle a,s\rangle+e)\in\Z_q^{n'}\times\Z_q$ with uniform $a$ and $s$ and errors $e$ rounded from a continuous Gaussian of width $\alpha q$ from $m$ uniform pairs; a stateless oracle accepts each query with a probability depending only on the query, and its advantage is the difference of its acceptance probabilities on the two distributions. The \emph{gap densest-sublattice problem} in rank $n$ within $\gamma\ge1$ is the promise problem: given a basis of a lattice $L\subset\Q^n$ of rank $n$ and a rational $d>0$ such that $\ndmin(L)\le d$ or $\ndmin(L)>\gamma d$, decide which holds; it is a gap version of \cite[Definition~4.1]{dadush19}, as in \cite[Theorem~1.3]{ant26p4}.

\begin{theorem}\label{thm:main}
For every $c\ge1$ there are a number $C$ and a classical probabilistic algorithm with the following property. Let $n\ge3$, $q\ge2$ and $k,m,p\ge1$ be integers, and $0<\alpha<1$ with rational $\alpha^2$, such that $k,m,p,1/\alpha\le n^c$ and $\alpha q\ge2^{n/2}$; put $T_0=\ln n+\sqrt{k\ln\ln n}$. Given these numbers, a basis of a lattice $L\subset\Q^n$ of rank $n$, a rational $d>0$ and a stateless oracle with advantage at least $1/p$ on $\LWE_{kn,m,q,\alpha}$, the algorithm decides, with probability at least $2/3$, whether
\[
\ndmin(L)\le d\qquad\text{or}\qquad \ndmin(L)>C\sqrt{kn}\,T_0\,(T_0/\alpha)^{1/k}\,d,
\]
in time $(n(\ln n)^k)^C$, times a polynomial in the bit length of the input.
\end{theorem}

Theorem~\ref{thm:main} is \cite[Theorem~1.3]{ant26p4} with the $T_0$ and the running time of \cite[Theorem~1.2]{ant26p4}; \cite[Theorem~1.3]{ant26p4} has $T_0=\ln n+\sqrt{k\ln n}$ and running time $n^{Ck}$. For bounded $k$ the two bounds agree up to constants. For $k=\Theta(\log n/\log\log n)$, the regime of the $\tilde O(n)$ factor of \cite{ant26p4}, $(\ln n)^k$ is polynomial in $n$ while $n^{Ck}$ is not.

\begin{corollary}[Encryption]\label{cor:enc}
Let $c\ge1$ and let $c_0\ge1$ be an integer. For $n\ge4$ let $q=2^n$, let $k$ be the largest integer with $\lceil\log_2n\rceil^k\le n^{c_0}$, $m=(kn+1)n+2n$ and $\alpha=1/(8\lceil\log_2n\rceil\sqrt m)$, and consider the scheme of \cite[Section~5]{regev09} in dimension $kn$ with these parameters \cite[Definition~8.1]{ant26p4}. Suppose that a probabilistic polynomial-time adversary has advantage at least $n^{-c}$ against its IND-CPA security, for infinitely many $n$. Then there are a number $C$, depending on $c$ and $c_0$ only, and a classical probabilistic polynomial-time algorithm that solves the gap densest-sublattice problem in rank $n$ within $C\sqrt n\,(\ln n)^{3/2+1/c_0}$ for all but finitely many of these $n$.
\end{corollary}

\begin{remark}[Comparison]\label{rem:compare}
The identity map reduces GapSVP in rank $n$ within $\sqrt n\,\gamma$ to the gap densest-sublattice problem within $\gamma$: if $\lambda_1(L)\le d$ then $\ndmin(L)\le d$, and if $\lambda_1(L)>\sqrt n\,\gamma d$ then $\ndmin(L)\ge\lambda_1(L)/\sqrt n>\gamma d$. So the assumption of Corollary~\ref{cor:enc} is implied by the assumption of \cite[Corollary~1.4(b)]{ant26p4}, hardness of GapSVP within $Cn(\ln n)^{3/2+1/c_0}$. In the other direction, the map $d\mapsto\sqrt n\,d$ reduces the gap densest-sublattice problem within $\gamma$ to GapSVP within $\gamma/\sqrt n$. The assumption of Corollary~\ref{cor:enc} therefore lies between hardness of GapSVP within $Cn(\ln n)^{3/2+1/c_0}$, which implies it, and hardness of GapSVP within $C(\ln n)^{3/2+1/c_0}$, which it implies. For bounded $k$, the analogue of Corollary~\ref{cor:enc} with factor $Cn^{1/2+1/k}(\ln n)^{1+2/k}$ already follows from \cite[Theorem~1.3]{ant26p4}, as \cite[proof of Corollary~1.4]{ant26p4} notes for GapSVP.
\end{remark}

\section{Proofs}\label{sec:proofs}

\begin{proposition}[Bost's question, after Chen--Yuan]\label{prop:mult}
For all lattices $U,U'\ne0$, $\ndmin(U\otimes U')=\ndmin(U)\,\ndmin(U')$.
\end{proposition}

\begin{proof}
Chen and Yuan prove, for nonzero Hermitian adelic vector bundles $\overline E,\overline F$ on a proper adelic curve whose field is countable and of characteristic $0$, that $\mumax(\overline E\otimes\overline F)=\mumax(\overline E)+\mumax(\overline F)$ \cite[Theorem~1.2]{chenyuan26}; for number fields this is Bost's conjecture \cite[Section~1.2, Conjecture~1.1 and the equivalence after it]{chenyuan26}, \cite[Problems~1.3--1.5]{bostchen13}. We apply it on the standard adelic curve of $\Q$ (the places of $\Q$ with counting measure).

A lattice $U$ with a $\Z$-basis $(e_i)$ in a Euclidean space defines the Hermitian adelic vector bundle $\overline U$ on $U_\Q=\Q\otimes U$ with the given inner product at the Archimedean place and, at each prime $p$, the sup norm in the basis $(e_i)$ \cite[Section~2.6, (2.9)]{chenyuan26}; its slope is $\widehat\mu(\overline U)=-\ln\covol(U)/\rk U=-\ln\nd(U)$, because the factor $\nu(\Omega_\infty)$ in \cite[(2.10)]{chenyuan26} equals $1$ on the standard adelic curve of $\Q$ \cite[Section~2.6]{chenyuan26}. For $K=\Q$ this is Stuhler's slope formalism for Euclidean lattices \cite[Section~1.2]{chenyuan26}, \cite{stuhler76}. Two identifications are needed.

\emph{Subspaces.} The maximal slope $\mumax(\overline U)$ is the maximum of $\widehat\mu$ over the nonzero $\Q$-subspaces $W\subseteq U_\Q$ with the induced norms \cite[Section~2.4]{chenyuan26}. The lattice $V=W\cap U$ is saturated, hence a direct summand of $U$, so a $\Z$-basis of $V$ extends to one of $U$; therefore the restriction of the $p$-adic sup norm of $U$ to $W\otimes\Q_p$ is the sup norm of $V$, and $W$ with its induced norms is $\overline V$. A sublattice that is not saturated has its covolume multiplied by its index in its saturation. Hence $\mumax(\overline U)=-\ln\ndmin(U)$.

\emph{Tensor products.} Let $(e_i)$ and $(f_j)$ be $\Z$-bases of $U\subset\R^r$ and $U'\subset\R^{r'}$. The tensor product of Hermitian adelic vector bundles \cite[Section~2.3]{chenyuan26} carries the Hilbert--Schmidt inner product $\langle x\otimes y,x'\otimes y'\rangle=\langle x,x'\rangle\langle y,y'\rangle$ at the Archimedean place and the $\varepsilon$-tensor norm at each prime $p$. For sup norms the latter is the sup norm in the basis $(e_i\otimes f_j)$: the dual norms are sup norms in the dual bases, the ultrametric inequality gives $|(\ell\otimes m)(z)|_p\le\max_{i,j}|z_{ij}|_p\,\|\ell\|_*\|m\|_*$ for $z=\sum z_{ij}e_i\otimes f_j$, and $\ell=e_i^*$, $m=f_j^*$ attain it. The matrices $e_if_j^{\mathsf T}$ are linearly independent in $\R^{r\times r'}$, and $\langle xy^{\mathsf T},x'y'^{\mathsf T}\rangle_{\mathrm F}=\langle x,x'\rangle\langle y,y'\rangle$; so $x\otimes y\mapsto xy^{\mathsf T}$ is an isometric isomorphism of $U\otimes_\Z U'$ onto the lattice $U\otimes U'$ of Section~\ref{sec:results}, and $\overline U\otimes\overline{U'}=\overline{U\otimes U'}$ at every place.

With these identifications, \cite[Theorem~1.2]{chenyuan26} for $\overline U$ and $\overline{U'}$ reads
\[-\ln\ndmin(U\otimes U')=-\ln\ndmin(U)-\ln\ndmin(U').\] The authors also formalize a version for Hermitian vector bundles over rings of integers of number fields in Lean (\texttt{maxSlope\_tensor} in their repository).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We follow \cite[proof of Theorem~1.2, p.~35]{ant26p4}; constants depend on $c$. Let $\gamma$ be the approximation factor of \cite[Definition~3.7]{ant26p4} for these parameters and for $\varepsilon=M^{-20}W^{-2k}$ as in \cite[(7.5) and Theorem~7.15]{ant26p4}. That proof shows that $\sqrt n\,\gamma$ is at most the approximation factor $C\sqrt k\,n\,T_0(T_0/\alpha)^{1/k}$ of \cite[Theorem~1.2]{ant26p4}, by \cite[(3.3)]{ant26p4}; so $\gamma\le C\sqrt{kn}\,T_0(T_0/\alpha)^{1/k}$, and the no-instances of Theorem~\ref{thm:main} satisfy $\ndmin(L)>\gamma d$.

\emph{Large rank.} If the condition (Large rank) of \cite{ant26p4} holds, run Algorithm~7.14 of \cite{ant26p4}. By \cite[Theorem~7.15(b)]{ant26p4}, if $\ndmin(L)>\gamma d$ and the oracle has advantage at least $1/p$, it outputs no with probability at least $0.8$. By \cite[Theorem~7.15(a)]{ant26p4} it outputs yes with probability at least $0.9$ if $\lambda_1(L)\le d$, and by \cite[Remark~7.17]{ant26p4} the same holds under the weaker promise $\ndmin(L)\le d$ provided that $\ndmin$ is multiplicative on tensor products of lattices; the remark uses this for $\ndmin(\Gamma^*)$ with $\Gamma=\sigma\Gamma_0\otimes D$, where $\Gamma_0$ is a densest sublattice of the current lattice, and only the inequality $\ndmin(\Gamma_0^*\otimes D^*)\ge\ndmin(\Gamma_0^*)\,\ndmin(D^*)$ is needed. Proposition~\ref{prop:mult} supplies the hypothesis. The remark is stated for the exact restart operator $P$; the machine uses a rounded $\hat P\succeq P$ with $\|\hat P-P\|\le\varepsilon$, for which the restart bound holds with the factor $(1+\varepsilon)^2(1+12/t^2)$, as \cite[Appendix~A.3, p.~42]{ant26p4} shows for the vector $u_0$. The bounds on the number of steps, repetitions and $m_*$ are those of \cite[proof of Theorem~1.2]{ant26p4}, at most $(n(\ln n)^k)^C$.

\emph{Small rank.} Otherwise $n\le C(\ln n+k\ln\ln n)$. Compute $u\in L\setminus\{0\}$ with $\|u\|\le1.01\lambda_1(L)$ in time $2^{O(n)}\le(n(\ln n)^k)^C$ by the algorithm of \cite{mv13}, as in \cite[proof of Theorem~1.2]{ant26p4}, and answer yes if and only if $\|u\|\le1.01\sqrt n\,d$. If $\ndmin(L)\le d$ then $\|u\|\le1.01\lambda_1(L)\le1.01\sqrt n\,\ndmin(L)\le1.01\sqrt n\,d$. If $\ndmin(L)>C\sqrt{kn}\,T_0(T_0/\alpha)^{1/k}d$ with $C\ge2$, then $\|u\|\ge\lambda_1(L)\ge\ndmin(L)>2\sqrt n\,d$, since $T_0\ge1$ and $T_0/\alpha>1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:enc}]
The proof of \cite[Corollary~1.4]{ant26p4} applies Theorem~1.2 of \cite{ant26p4}, with $\lceil4n^c\rceil$ in place of $p$, to the stateless oracle that \cite[Lemma~8.2]{ant26p4} builds from the adversary. Apply Theorem~\ref{thm:main} to the same oracle. In the regime of part (b) that proof shows that the running time is polynomial in $n$, that $k\le C\ln n$, $T_0\le C\ln n$ and $(T_0/\alpha)^{1/k}\le C(\ln n)^{1/c_0}$ \cite[p.~37]{ant26p4}. Hence $C\sqrt{kn}\,T_0(T_0/\alpha)^{1/k}\le C\sqrt n(\ln n)^{1/2+1+1/c_0}$.
\end{proof}

\begin{remark}[Other consequences]
\cite[Corollary~8.4]{ant26p4}, on the smoothing parameter, uses \cite[Theorem~1.3]{ant26p4} as a black box; with Theorem~\ref{thm:main} in its place it holds with the running time of Theorem~\ref{thm:main}, so at $k=\Theta(\log n/\log\log n)$ it decides the smoothing-parameter gap problem within $\sqrt n$ times a polylogarithmic factor in polynomial time. The proof of the polynomial-modulus \cite[Corollary~8.3]{ant26p4} (p.~39) runs the algorithm of \cite[Theorem~1.2]{ant26p4} and uses \cite[Theorem~7.15(a)]{ant26p4} for the yes side for every oracle; with Theorem~\ref{thm:main} it solves the gap densest-sublattice problem within $C\sqrt n(\ln n)^{3/2+(1+c)/c_0}$ in place of GapSVP within $Cn(\ln n)^{3/2+(1+c)/c_0}$.
\end{remark}

\paragraph{Credits and scope.} The reductions, Remark~7.17 and every bound used above are those of \cite{ant26p4}, a paper in Anthropic's formal-mathematics release whose results were found by an AI model and whose main statements are formalized in Lean (Remark~7.17 is formalized with Bost's question as its hypothesis). The multiplicativity is the theorem of Chen and Yuan \cite{chenyuan26}, which completes the programme of Bost \cite{bost97}, Bost--Chen \cite{bostchen13}, Chen \cite{chen09} and André \cite{andre11}. This note only records that the hypothesis of Remark~7.17 is now a theorem. Its statements concern asymptotic classical reductions; they say nothing about concrete parameters.

\end{document}